\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[letterpaper,textwidth=5.75in,textheight=9.06in]{geometry}
\usepackage{mathtools}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\inner}[2]{\langle #1,#2\rangle}

\title[One fifth for odd bipartite M\"obius ladders]{A one-fifth density bound for odd bipartite M\"obius ladders}
\author{Jack Koch}
\date{December 29, 2026}

\begin{document}

\begin{abstract}
Let \(M_m\) be the M\"obius ladder with \(m\) rungs, where \(m\ge5\) is odd. We prove that every kernel \(P\) on a product of probability spaces with both marginals one and \(0\le P\le5\) satisfies
\[
t(M_m,P)\ge 1+\frac{t(C_4,P)-1}{100}.
\]
In particular, odd bipartite M\"obius ladders satisfy Sidorenko's inequality on biregular bipartite hosts of density at least \(1/5\). At small fourth spectral moment, the proof combines estimates on the positive and negative spectra of the rung operator and distributes the resulting costs over pairs of singular values. At larger moment, it uses a shifted trace test. The scalar inequalities are certified by exact arithmetic.
\end{abstract}

\maketitle

\section{Introduction}

For a bipartite graph \(F\) with specified parts \(L\) and \(R\) and a bounded nonnegative kernel \(W\) on a product of probability spaces \((X,\mu)\times(Y,\nu)\), define
\[
 t(F,W)=\int_{X^L\times Y^R}
          \prod_{ij\in E(F)} W(a_i,b_j)\,d\mu^L(\mathbf a)\,d\nu^R(\mathbf b).
\]
The vertex labels are sampled independently, so repetitions are allowed. Sidorenko's inequality is the bound \(t(F,W)\ge p^{|E(F)|}\), where \(p=\int W\,d\mu\,d\nu\) \cite{sidorenko}. The general conjecture has a counterexample \cite{openai}, and the ten-vertex M\"obius ladder \(K_{5,5}\setminus C_{10}\) is a classical test case in its own right \cite{lee-schulke}.

For odd \(m\ge5\), let \(M_m\) have two copies of \(\mathbb Z/m\mathbb Z\) as its parts, with edges from \(i\) on the left to \(i-1,i,i+1\) on the right. The edges of offsets \(\pm1\) form a single \(2m\)-cycle: following it in one direction increases the index by one and alternates shores at each step. The offset-zero edges join antipodal vertices. For \(m=5\), the complementary edges in \(K_{5,5}\) are the offsets \(\pm2\), which likewise form a ten-cycle.

\begin{theorem}\label{thm:main}
Let \(P\colon X\times Y\to[0,5]\) be measurable on a product of probability spaces, with
\[
 \int_Y P(a,b)\,d\nu(b)=1\quad\text{for a.e.\ }a,\qquad
 \int_X P(a,b)\,d\mu(a)=1\quad\text{for a.e.\ }b .
\]
For every odd \(m\ge5\),
\begin{equation}\label{eq:main}
 t(M_m,P)\ge 1+\frac{t(C_4,P)-1}{100}.
\end{equation}
In particular \(t(M_m,P)=1\) holds exactly when \(P=1\) almost everywhere.
\end{theorem}

\begin{corollary}\label{cor:graphs}
Let \(W\) be the adjacency kernel of a biregular bipartite graph with nonempty shores, equipped with their uniform probability measures. If its density \(p\) is at least \(1/5\), then, for the specified orientation and every odd \(m\ge5\),
\[
 t(M_m,W)\ge p^{3m}
 \left(1+\frac{t(C_4,W)/p^4-1}{100}\right)\ge p^{3m}.
\]
The same inequality holds for an ordinary regular simple graph with \(p=2|E|/|V|^2\ge1/5\), with the two label spaces both equal to the vertex set.
\end{corollary}

\begin{proof}
In both cases \(P=W/p\) has marginal integrals one and is bounded by five. Apply Theorem~\ref{thm:main} and rescale the edge factors, using \(t(C_4,P)\ge 1\) by two applications of Cauchy--Schwarz.
\end{proof}

Peng and Wu \cite{peng-wu} develop the rung-operator method and prove the bound for biregular kernels with \(P\le13/5\) for all odd \(m\ge5\), with separate bounds at larger lengths, and with a different sparse-host criterion for five rungs. Davis \cite{davis} proves the bound for all odd \(m\ge5\) with \(P\le4\). The abelian sum-kernel setting, which includes Green's Problem~12 \cite{green}, admits lower density thresholds for the ten-vertex pattern. Liu \cite{liu} proves a threshold of \(2/19\), and Pullagurla \cite[Corollary~2]{pullagurla} reports \(4/39\). Pullagurla also treats square regular simple bipartite hosts of order at most \(800\) per shore and density below \(4/39\). Theorem~\ref{thm:main} concerns biregular kernels with arbitrary underlying label spaces.

The rung operator and rectangle positivity below follow Peng and Wu, and the organization by fourth spectral moment follows the quarter-density argument. The fold and shifted test used for large moment are due to Liu \cite[\S\S1--2]{liu}. Liu also uses positive spectral tests in the abelian case \cite[\S3]{liu}. Here the small-moment argument tests individual singular functions of a general rectangular kernel, estimates their cubic interactions by Bessel's inequality, and distributes the resulting single-index costs over pairs. Section~\ref{sec:certificates} gives the finite certificates.

\section{The rung operator}\label{sec:rung}

Until Section~\ref{sec:limit}, take \(X,Y\) finite with strictly positive base masses, and abbreviate \(d\mu(a)\,d\nu(b)\) by \(da\,db\). Regard kernels on \(X\times Y\) as operators from \(L^2(\nu)\) to \(L^2(\mu)\). Put \(U=P-1\) and take a real singular expansion
\[
 U(a,b)=\sum_{i=1}^{\ell} s_i f_i(a)g_i(b),\qquad s_i>0.
\]
The two orthonormal families are centered. Since \(P\) is a contraction by Jensen and the marginal identities, \(s_i\le1\). The squared norms of the sections satisfy
\begin{equation}\label{eq:section}
 \sum_i s_i^2 f_i(a)^2\le4,\qquad \sum_i s_i^2 g_i(b)^2\le4,
\end{equation}
by \(P^2\le5P\) and \(\int (P-1)^2=\int P^2-1\) in each section. Let
\[
 x=\sum_i s_i^4=t(C_4,P)-1,\qquad e=x^{1/4}.
\]
The four-cycle identity follows by taking \(\tr((PP^*)^2)\), since the constant mode is orthogonal to the centered ones. We have \(x\le\sum_i s_i^2\le4\), and we may assume \(x>0\).

On the probability space of rungs \((a,b)\) with law \(d\pi(a,b)=P(a,b)\,da\,db\), let \(T\) have the symmetric kernel
\[
 T((a,b),(c,d))=P(a,d)P(c,b),\qquad h=T1,\qquad D=M_h,
\]
where \(M_h\) denotes multiplication by \(h\). The operator acts on \(L^2(\pi)\) and powers and diagonal kernels are taken with respect to \(\pi\). Expanding the cyclic trace gives
\begin{equation}\label{eq:trace}
 t(M_m,P)=\tr T^m .
\end{equation}
Indeed the law supplies the \(m\) offset-zero factors, and the \(m\) copies of \(T\) supply the \(2m\) factors at offsets \(\pm1\).

Write \(\rho\) for the largest eigenvalue of \(T\) and \(-n_j\) for its negative eigenvalues, counted with multiplicity. For any real \(w\), entrywise nonnegativity gives \(\lvert\inner{w}{Tw}\rvert\le\inner{|w|}{T|w|}\). Hence \(\|T\|=\rho\) and \(n_j\le\rho\). Put \(m_j=\int h^j\,d\pi\) and \(V=\int(h-1)^2\,d\pi\). As kernels on the original product space,
\[
 h=PP^*P=1+UU^*U .
\]
Thus \(m_1=1+x\), and the Rayleigh quotient of \(1\) and the norm of \(T1\) give
\begin{equation}\label{eq:moments}
 1+x\le\rho\le5,\qquad \rho^2\ge m_2=1+2x+V,\qquad
 V\le5\sum_i s_i^6\le5x.
\end{equation}
Here \(V\le5\|UU^*U\|_{L^2(\mu\times\nu)}^2\). For a fixed rung \((a,b)\), \(h(a,b)\) is the average of \(P(c,d)\) under the probability laws \(P(c,b)\,dc\) and \(P(a,d)\,dd\), so \(0\le h\le5\). This also gives \(\rho\le5\) by the symmetric kernel row-sum bound, or directly by Cauchy--Schwarz. Finally
\begin{equation}\label{eq:hbound}
 h\le \min(5,1+4e)
\end{equation}
because \(\left|\sum_i s_i^3 f_i(a)g_i(b)\right|\le (\max_i s_i)\left(\sum_i s_i^2 f_i(a)^2\sum_i s_i^2 g_i(b)^2\right)^{1/2}\).

\begin{lemma}[Rectangle positivity and diagonal bounds]\label{lem:rectangle}
On \(L^2(\pi)\) one has \(S:=T+D/3\succeq0\), and on the support of \(\pi\),
\begin{equation}\label{eq:diagonal}
 T^2(I,I)\le25h(I),\qquad h(I)^4\le T^3(I,I)\le25h(I)^2.
\end{equation}
\end{lemma}

\begin{proof}
Weight a rectangle by the product of its four \(P\)-factors. For a real test function \(w\) on rung space, denote the integrals of a corner square, a same-row product, a same-column product, and an opposite product by \(A,B,C,E\), respectively. Then \(A=\inner{w}{Dw}\) and \(E=\inner{w}{Tw}\). Fixing the two rows gives a product of identical measures on the two column variables. In that product, \(B\) integrates the square of the column integral of \(w\) on one row, and \(E\) the product of the integrals on the two rows. Averaging the two row squares gives \(B\ge |E|\). Fixing the two columns gives \(C\ge |E|\). The integral of the squared alternating sum of the corner values is \(4(A+E-B-C)\), so \(A+3E\ge0\).

Since \(0\le T\le25\) at the level of kernel values, the upper bounds follow by bounding one factor by 25, the middle factor in the cubic case. For \(I=(a,b)\), use the probability laws \(P(c,b)\,dc\) and \(P(a,d)\,dd\) on the two shores. Under these laws the mean of \(P(c,d)\) is \(h(I)\) and its four-cycle density is \(T^3(I,I)\) by expansion. To bound that density, if \(K\) is a kernel for these laws then its four-cycle density is \(\E_{c,c'}(\E_d K(c,d)K(c',d))^2\). Two applications of Cauchy--Schwarz bound this below by \((\E_{c,d}K(c,d))^4\).
\end{proof}

\section{Positive and negative spectral estimates}\label{sec:spectral}

Define
\[
 d_i=\frac{f_i(a)-g_i(b)}{\sqrt2},\qquad
 d_{ij}=\frac{f_i(a)g_j(b)-f_j(a)g_i(b)}{\sqrt2}\quad(i<j).
\]
Adjoin the constant mode \(s_0=1,\ f_0=g_0=1\) to the singular expansion, and write \(\phi_{ij}(a,b)=f_i(a)g_j(b)\). Then \(T=\sum_{i,j\ge0}s_i s_j\,\phi_{ij}\otimes\phi_{ji}\), with outer products taken in \(L^2(\pi)\). Each pair of interchanged indices gives the difference of the squares of the symmetrized and antisymmetrized overlaps. For a negative unit eigenvector \(w\) with eigenvalue \(-n\), dropping the nonnegative squares yields
\begin{equation}\label{eq:neg}
 n\le \sum_i s_i|\inner{w}{d_i}|^2
       +\sum_{i<j} s_i s_j|\inner{w}{d_{ij}}|^2.
\end{equation}

Set
\[
 \tau=\frac{26}{25},\quad r_{ij}^2=\frac{(s_i-s_j)^2}{s_i^2+s_j^2},
 \quad D_i=1-s_i+\tau,\quad D_{ij}=5+\frac{4r_{ij}^2}{\tau}.
\]
We claim that the Gram matrix of these two families is bounded above by the diagonal with entries \(D_i,D_{ij}\). The \(d_i\) are orthogonal with squared norms \(1-s_i\) because
\(\int f_i(a)g_j(b)\,d\pi=s_i\mathbf 1_{i=j}\) and the two marginals are one. The \(d_{ij}\) are orthonormal under \(\mu\times\nu\), so their Gram matrix under \(\pi\) is bounded by \(5I\). For coefficients \(\alpha_i\), put \(F=\sum_i\alpha_i f_i\), \(G=\sum_i\alpha_i g_i\). Then
\[
 z_{ij}:=\inner{\sum_k\alpha_k d_k}{d_{ij}}
  =\frac{s_j-s_i}{2}\left(\int F f_i f_j\,d\mu+\int Gg_i g_j\,d\nu\right).
\]
This identity follows by integrating one shore in each term using the singular equations. From \((A+B)^2\le2(A^2+B^2)\), Bessel's inequality, and \eqref{eq:section},
\begin{align*}
 \sum_{i<j:\,r_{ij}>0}\frac{z_{ij}^2}{r_{ij}^2}
 &\le \frac12\sum_i s_i^2\sum_{j\ne i}
       \left[\left(\int Ff_if_j\,d\mu\right)^2
             +\left(\int Gg_ig_j\,d\nu\right)^2\right]\\
 &\le 2\|F\|_2^2+2\|G\|_2^2=4\sum_i\alpha_i^2 .
\end{align*}
In particular \(z_{ij}=0\) when \(r_{ij}=0\). For coefficients \(\beta_{ij}\) the mixed term \(2\sum_{i<j}z_{ij}\beta_{ij}\) is therefore at most
\(\tau\sum_i\alpha_i^2+(4/\tau)\sum_{i<j}r_{ij}^2\beta_{ij}^2\).
This proves the Gram bound.

The normalized vectors \(d_i/\sqrt{D_i}\) and \(d_{ij}/\sqrt{D_{ij}}\) have Gram matrix bounded by the identity, so their squared overlaps with a unit vector sum to at most one. Use these overlaps as weights in Jensen's inequality for the fifth power, with any missing weight placed at zero. The values being averaged in \eqref{eq:neg} are \(s_iD_i\) and \(s_i s_jD_{ij}\), respectively. Summing over an orthonormal basis of negative eigenvectors and applying Bessel gives
\begin{equation}\label{eq:neg5}
 \sum_j n_j^5\le
 \sum_i s_i^5(1-s_i)D_i^4+5\sum_{i<j}(s_i s_j)^5D_{ij}^4 .
\end{equation}

For the positive spectrum, use the orthonormal system \(1,v_1,\ldots,v_\ell\), where
\[
 v_i=\frac{f_i(a)+g_i(b)}{\sqrt{2(1+s_i)}}.
\]
Write \(q_i=\inner{v_i}{Tv_i}\) and \(z_+=\max(z,0)\). Jensen for \(z\mapsto(z_+)^5\) in a \(T\)-eigenbasis, followed by Bessel, gives
\begin{equation}\label{eq:pos5}
 \tr(T_+^5)\ge (1+x)^5+\sum_i(q_i)_+^5 ,
\end{equation}
where \(T_+\) is the positive part of \(T\). Put \(F_{ijk}=\int f_if_jf_k\,d\mu\) and \(G_{ijk}=\int g_i g_jg_k\,d\nu\). From the swap expansion,
\begin{equation}\label{eq:qi}
 q_i=s_i(1+s_i)+
 \frac{\sum_{j,k} s_j s_k
      (s_k F_{ijk}+s_j G_{ijk})(s_j F_{ijk}+s_k G_{ijk})}{2(1+s_i)}.
\end{equation}
The two overlaps for the constant mode paired with index \(i\) both equal
\(\sqrt{(1+s_i)/2}\) and give the first term. The remaining overlaps \(\inner{v_i}{\phi_{jk}}\) are \((s_k F_{ijk}+s_j G_{ijk})/\sqrt{2(1+s_i)}\).

The product in \eqref{eq:qi} is at least \(-\tfrac12(s_j-s_k)^2(F_{ijk}^2+G_{ijk}^2)\), by \(2FG\ge-(F^2+G^2)\). Let \(M_i=\max\{s_i^2,\sqrt{x-s_i^4}\}\), so \(s_j^2\le M_i\) for all \(j\). Using the ratio of the smaller to the larger of \(s_j,s_k\), the scalar bound
\(z(1-z)^2\le(17/125)(1+z^2)\) for \(0\le z\le1\), certified in Section~\ref{sec:certificates}, gives
\[
 s_j s_k(s_j-s_k)^2\le \frac{17}{125}M_i(s_j^2+s_k^2).
\]
By Bessel and \eqref{eq:section},
\(\sum_{j,k}s_j^2 F_{ijk}^2\le \int f_i^2\sum_j s_j^2 f_j^2\,d\mu\le4\).
The same bound holds with the weights \(s_k^2\), or with \(G_{ijk}\). Hence
\begin{equation}\label{eq:qi-bound}
 q_i\ge s_i(1+s_i)-\frac{68}{125}\frac{M_i}{1+s_i}.
\end{equation}

\section{The fifth trace at small fourth moment}\label{sec:small}

Suppose \(0<x\le1/32\). For \(u\in(0,1]\) define
\begin{align*}
 H(u)&=\max\left\{u^2,\frac{41}{40}-\frac58u^4\right\},\qquad
 B=\frac{499}{100}+10e^4,\\
 f(u)&=eu(1-eu)(1+\tau-eu)^4\\
 &\quad-eu\left(1+eu-\frac{68eH(u)}{125u(1+eu)}\right)_+^5,
 \qquad f(0)=0.
\end{align*}
The tangent to \(\sqrt{z}\) at \(z=16/25\), evaluated at \(z=1-u^4\), gives \(41/40-5u^4/8\ge\sqrt{1-u^4}\). Thus with \(u_i=s_i/e\), \(M_i\le e^2H(u_i)\). By \eqref{eq:qi-bound}, the single-index term in \eqref{eq:neg5} minus the corresponding positive contribution in \eqref{eq:pos5} is at most \(s_i^4 f(u_i)\).

We use the following three-variable inequality, certified in Section~\ref{sec:certificates}. For \(0\le e\le421/1000,\ 0\le u,r\le1,\ v=ur,\ u^4+v^4\le1\),
\begin{equation}\label{eq:pairs}
\begin{aligned}
 &(1-v^4)(B-f(u))+(1-u^4)(B-f(v))\\
 &\quad\ge 5 e^6 u^2 r
 \left(5+\frac4{\tau}\frac{(1-r)^2}{1+r^2}\right)^4(1-u^4)(1-v^4).
\end{aligned}
\end{equation}
The range covers \(x\le1/32\) since \((421/1000)^4>1/32\).

Let \(a_i=u_i^4\), so \(\sum_i a_i=1\). If at least two singular values are positive, apply \eqref{eq:pairs} to every unordered pair, taking \(u\) to be the larger of \(u_i,u_j\) and \(v\) the smaller. Multiply by \(a_ia_j/[(1-a_i)(1-a_j)]\). Summing the left sides gives \(\sum_i a_i(B-f(u_i))\), because \(\sum_{j\ne i}a_j=1-a_i\). The right sides sum to \(5\sum_{i<j}(s_i s_j)^5D_{ij}^4/x\). If there is only one positive singular value, the pair sum is empty and the corresponding single-index term is at most \(x(1+\tau)^4/4<(499/100)x\), using \(s_i(1-s_i)\le1/4\). In either case \eqref{eq:neg5} and \eqref{eq:pos5} now give
\begin{equation}\label{eq:small5}
 \tr T^5\ge (1+x)^5-Bx\ge 1+x/100 ,
\end{equation}
where the last inequality retains the terms through \(10x^2\) in the binomial expansion.

\section{The fifth trace at larger fourth moment}\label{sec:large}

Assume \(x\ge1/32\). We give the fold and shifted-test argument of Liu \cite[\S\S1--2]{liu} in the present notation to make its applicability on two probability spaces explicit.

\begin{lemma}[Fourth-trace fold]\label{lem:fold}
One has \(\tr T^4\le\tr DT^3\).
\end{lemma}

\begin{proof}
Set \(H_{abc}=\int P(a,y)P(b,y)P(c,y)\,dy\).
Expanding the cube density gives
\[
 \tr T^4=\int H_{abc}H_{acd}H_{abd}H_{bcd}\,da\,db\,dc\,dd.
\] Averaging squares on the first two factors, and swapping \(b,d\) in one resulting term, bounds this by \(\int H_{abc}^2 H_{abd}H_{bcd}\). Expand the last two factors with columns \(y,z\) and integrate out \(d\) to get
\[
 \int B_b(y,z)U_b(y,z)\,db\,dy\,dz ,
\]
where
\[
 \begin{aligned}
 B_b(y,z)&=P(b,y)P(b,z)\int P(d,y)P(d,z)\,dd,\\
 U_b(y,z)&=\int P(a,y)P(c,z)H_{abc}^2\,da\,dc .
 \end{aligned}
\]
Expand \(H_{abc}^2\) with columns \(l,k\). This expresses \(U_b(y,z)\) as the Gram kernel of
\(y\mapsto\int P(a,y)P(a,l)P(a,k)\,da\) with weight \(P(b,l)P(b,k)\) on \(l,k\). It follows that
\[
 2U_b(y,z)\le U_b(y,y)+U_b(z,z).
\]
By symmetry and nonnegativity of \(B_b\), the bound becomes
\(\int B_b(y,z)U_b(y,y)\,db\,dy\,dz\). The definitions give \(U_b(y,y)=T^3((b,y),(b,y))\) and \(\int B_b(y,z)\,dz=P(b,y)h(b,y)\). This is the claimed trace bound.
\end{proof}

Fix \(r=4/125\), \(A=rI-D/6\), and \(J=T^2+AT\). Cyclicity of trace and \(D/3=2(rI-A)\) give
\[
\begin{aligned}
 \tr J^*SJ={}&\tr T^5+\tr(T^2ATA)-4\tr(T^3 A^2)\\
 &+4r\tr(T^3 A)+2r\tr T^4+\tfrac13\tr(T^2DA^2).
\end{aligned}
\]
The kernel \(T^2(I,K)T(K,I)\) is symmetric and nonnegative. Applying
\(2A(I)A(K)\le A(I)^2+A(K)^2\) to the multiplication values of \(A\) gives
\(\tr(T^2ATA)\le\tr(T^3 A^2)\). Apply Lemma~\ref{lem:fold} and the quadratic diagonal bound \eqref{eq:diagonal}. With \(z=T^3(I,I)\), this gives
\begin{equation}\label{eq:shift}
 \tr T^5\ge \tr J^*SJ+
 \int \left[\left(\frac{h^2}{12}-\frac{7rh}{3}-r^2\right)z
              -\frac{25h^2(h-6r)^2}{108}\right]d\pi(I).
\end{equation}

Set \(a=33/32\) and \(b=5a^2/6+ra>0\). Since \(J^*SJ\succeq0\), its trace is at least \(\inner{J1}{SJ1}\). Expanding positivity on \(J1-b1\) and using \(S1=4h/3\), this is at least
\[
 \frac{8b}{3}\inner{J1}{h}-\frac{4b^2}{3}m_1 .
\]
Similarly, the test \(h-a1\) gives
\(\inner{h}{Th}\ge (8a/3)m_2-(4a^2/3)m_1-m_3/3\).
Substitute \(\inner{J1}{h}=\inner{h}{Th}+rm_2-m_3/6\) to get
\begin{equation}\label{eq:test}
 \tr J^*SJ\ge
 \left(\frac{64ab}{9}+\frac{8br}{3}\right)m_2
 -\frac{4b}{3}m_3
 -\left(\frac{32ba^2}{9}+\frac{4b^2}{3}\right)m_1 .
\end{equation}
Define
\begin{equation}\label{eq:L}
\begin{aligned}
 L(h,z)={}&\left(\frac{64ab}{9}+\frac{8br}{3}\right)h^2
 -\frac{4b}{3}h^3
 -\left(\frac{32ba^2}{9}+\frac{4b^2}{3}\right)h\\
 &+\left(\frac{h^2}{12}-\frac{7rh}{3}-r^2\right)z
 -\frac{25h^2(h-6r)^2}{108}.
\end{aligned}
\end{equation}
At both \(z=h^4\) and \(z=25h^2\) and for \(0\le h\le5\), Section~\ref{sec:certificates} certifies
\begin{equation}\label{eq:line}
 L(h,z)\ge 1+\frac1{3200}+\frac{124}{25}(h-a).
\end{equation}
Because \(L(h,z)\) is affine in \(z\), \eqref{eq:line} applies throughout the interval in \eqref{eq:diagonal}. Now \eqref{eq:shift} and \eqref{eq:test} bound \(\tr T^5\) below by the integral of \(L(h,z)\). That integral is at least \(1+1/3200+(124/25)(1+x-a)\ge 1+x/100\), because \(1+x\ge a\). This finishes the five-rung estimate.

\section{Larger odd lengths}\label{sec:long}

We show that \(\rho^7-\sum_j n_j^7\ge 1+x/100\). First suppose \(x\le1/32\). By \eqref{eq:neg5} and the scalar inequality \(s(1-s)(1+\tau-s)^4\le2\) on \([0,1]\) from Section~\ref{sec:certificates}, the one-index contribution to \(\sum_j n_j^5\) is at most \(2x\). For the pair contributions, use \(a_i=s_i^4/x\) and \(z=2s_i s_j/(s_i^2+s_j^2)\). Then \(D_{ij}=5+50(1-z)/13\). The maximum of \(z(5+50(1-z)/13)^4\) on \([0,1]\) is at \(z=23/50\) since the derivative is \((115-50z)^3(115-250z)/13^4\). The value is less than \(1154\). Also
\[
 \begin{gathered}
 (a_i a_j)^{1/4}=\frac{z(\sqrt{a_i}+\sqrt{a_j})}{2},\\
 \frac12\sum_{i<j}a_i a_j(\sqrt{a_i}+\sqrt{a_j})
 =\frac12\sum_i a_i^{3/2}(1-a_i)\le\frac{1}{3\sqrt3},
 \end{gathered}
\]
where the last estimate maximizes \(\sqrt a(1-a)\) on \([0,1]\) and uses \(\sum_i a_i=1\). Thus the pair term in \eqref{eq:neg5} is at most \(5\cdot1154 x^{5/2}/(3\sqrt3)<1120 e^6x\). Since \(S\succeq0\), each \(n_j\) is at most \(\max h/3\le(1+4e)/3\). Consequently
\[
 \sum_j n_j^7\le \left(\frac{1+4e}{3}\right)^2(2+1120e^6)x
                   \le\frac{699}{100}x .
\]
The last scalar estimate follows by evaluating the increasing coefficient at \(e=421/1000\). By \eqref{eq:moments}, \(\rho^7\ge(1+x)^7\ge1+7x\), which gives the desired difference.

Next suppose \(x\ge1/32\). The function \(q(n)=n^5/(\rho+n)\) on \([0,\infty)\) is nonnegative, increasing and convex. Its first derivative is \(n^4(5\rho+4n)/(\rho+n)^2\) and its second derivative is \(n^3(20\rho^2+30\rho n+12n^2)/(\rho+n)^3\). For a unit negative eigenvector \(w_j\), \(S\succeq0\) implies \(n_j\le\int (h/3) w_j^2\,d\pi\). Jensen gives \(q(n_j)\le\int q(h/3)w_j^2\,d\pi\). Multiply by \(n_j^2(\rho+n_j)\) and sum. The multiplier \(\lambda^2(\rho-\lambda)\) is nonnegative on the entire spectrum, so we may include every eigenfunction. Using \eqref{eq:diagonal},
\begin{align*}
 \sum_j n_j^7
 &\le \int q(h/3)(\rho T^2-T^3)(I,I)\,d\pi(I)\\
 &\le \int \frac{25\rho h-h^4}{\rho+h/3}(h/3)^5\,d\pi .
\end{align*}
The integrand is increasing in \(\rho\), by differentiating the displayed quotient. For \((u,R)\in\{(3/2,4),(2,6),(5,18)\}\) and \(0\le h\le5\), the exact univariate check in Section~\ref{sec:certificates} gives
\begin{equation}\label{eq:seventh}
 \frac{25u h-h^4}{u+h/3}(h/3)^5
 \le \frac1{10}+\frac{h-1}{2}+R(h-1)^2 .
\end{equation}
For \(\rho\le3/2\), subtract the bound \(1/10+x/2+4V\) from \(\rho^7\ge (1+2x+V)^{7/2}\ge 1+7x+(7/2)V\). Using \(V\le5x\) and \(x\ge1/32>10/399\), this yields \(1+4x-1/10\ge1+x/100\). For \(3/2\le\rho\le2\) take \(R=6\) and for \(2\le\rho\le5\) take \(R=18\). Using \(V\le\rho^2-1-2x\), the difference is at least \(\rho^7-1/10-R(\rho^2-1)\). This is increasing on the respective intervals since \(7\rho^5>2R\) there, and at their left endpoints it exceeds \(1+4/100\). Since \(x\le4\), this is sufficient.

For odd \(m\ge7\), the positive spectrum contributes at least \(\rho^m\) and \(n_j^m\le \rho^{m-7}n_j^7\), so
\[
 \tr T^m\ge \rho^{m-7}\left(\rho^7-\sum_j n_j^7\right)\ge 1+x/100 .
\]
This proves \eqref{eq:main} on finite probability spaces via \eqref{eq:trace}.

\section{Passage to probability spaces}\label{sec:limit}

Approximate \(P\) in \(L^1(\mu\times\nu)\) by its conditional averages on finite product partitions. Such approximations exist because finite linear combinations of rectangle indicators are dense in \(L^1\) on the product. If \(Q\) is constant on the cells of such a partition and \(P_0\) denotes the corresponding average of \(P\), then \(\|P-P_0\|_1\le\|P-Q\|_1+\|Q-P_0\|_1\le2\|P-Q\|_1\) by contraction. The cap and both marginal constraints persist under averaging. Null cells can be omitted.

For fixed \(F\), telescoping the product over its edges bounds the difference of its densities for any two such kernels by \(|E(F)|5^{|E(F)|-1}\) times their \(L^1\) distance. Therefore \eqref{eq:main} passes to the limit. Finally for \(U=P-1\), centering gives \(t(C_4,P)-1=\|UU^*\|_{\mathrm{HS}}^2\), where \(\mathrm{HS}\) denotes the Hilbert--Schmidt norm. If this is zero, the Hilbert--Schmidt operator \(U\) is zero and its kernel vanishes almost everywhere. Conversely \(P=1\) almost everywhere gives \(t(M_m,P)=1\). This completes the proof of Theorem~\ref{thm:main}.

\section{Exact scalar certificates}\label{sec:certificates}

The accompanying \texttt{small.mjs} and \texttt{large.py} certify the polynomial and interval inequalities indicated above. The files take no input and use only standard-library arithmetic with arbitrary-precision integers or rationals. To reproduce the proof's finite checks, run the following in the verification directory with a BigInt-capable Node.js and Python~3 with assertions enabled.
\begin{verbatim}
node small.mjs
python3 -B large.py
\end{verbatim}

\subsection{Univariate bounds}
Given a polynomial \(p\) of degree at most \(d\), strict positivity of all coefficients of
\[
 (1+y)^d p\!\left(\frac{l+ry}{1+y}\right)
\]
implies \(p>0\) on \([l,r]\). The constant and leading coefficients check the endpoints. If any coefficient fails the test, bisect the interval and test both halves. The code tests exactly the polynomials obtained by subtracting the required lower bound from each of \(L(h,h^4)\) and \(L(h,25h^2)\) in \eqref{eq:line}; subtracting the left side of \eqref{eq:seventh} from the right and clearing its positive denominator; and taking
\[
 17-125z+267z^2-125z^3,\qquad 2-s(1-s)(51/25-s)^4 .
\]
We store both fifth-trace polynomials at degree six, padding the quartic with two zero coefficients. The checks use nine and six terminal intervals, respectively. The three tests of \eqref{eq:seventh} use five, five and nine terminal intervals. The ratio polynomial uses five terminal intervals. The code also checks the rational constants for the one-mode and seventh-power estimates.

\subsection{Three-variable bound}
The initial box for \eqref{eq:pairs} is
\[
 (e,u,r)\in[0,421/1000]\times[0,1]^2.
\]
Fix scale \(N=10^{15}2^{30}\), store numbers in units of \(1/N\), and round products and quotients outwards. Lower and upper endpoints for \(v=ur\) are computed by multiplying the corresponding endpoints with directed rounding. A box is infeasible only if the rounded lower bound on \(u^4+v^4\) exceeds one.

For \(w=u\) or \(w=v\), put \(\alpha=e_{\min}w_{\min}\) rounded down and \(\beta=e_{\max}w_{\max}\) rounded up. Bound the first term in \(f(w)\) by \(\beta(1-\alpha)(1+\tau-\alpha)^4\), rounded up. Bound the subtracted term below by \(\alpha\) times the fifth power of the positive part of
\[
 1+\alpha-
 \frac{68e_{\max}\max(w_{\max}^2,41/40-5w_{\min}^4/8)}
      {125w_{\min}(1+\alpha)} ,
\]
rounding the quotient up and the final product down. If \(w_{\min}=0\) use zero for the subtracted lower bound. This gives an upper bound for \(f(w)\). For a lower bound on the left side of \eqref{eq:pairs}, use the lower bound on \(B\), the upper bounds on \(f\), and the lower bounds on \(1-u^4,1-v^4\). Accept this test only when the lower bounds on both \(B-f\) factors are nonnegative. On the right side, use the upper endpoints in the monomial \(5e^6u^2r\), the lower endpoints in the decreasing factors \(1-u^4,1-v^4\), and \(r_{\min}\) in the decreasing ratio \((1-r)^2/(1+r^2)\). Accept the box only when the resulting lower bound on the left is at least the upper bound on the right.

Every unresolved box is split along a coordinate of largest width after weighting the widths by \(15,2,2\), and both children retain the split point. The tree has \(29{,}951\) visited boxes, \(14{,}921\) certified leaves and 55 infeasible leaves, with maximum depth 31. The program raises an error if it reaches an unresolved depth limit. An independent checker, \texttt{alternate.py}, verifies the same inequality with rational bounds on the residual divided by \(2-u^4-v^4\), which is at least one on the feasible domain. Its tree has \(1124\) certified leaves and two infeasible leaves. It can be run with \texttt{python3 -B alternate.py}.

\section*{Contributions}

Jack Koch initiated and directed the research. AI agents developed the proof, wrote the verification code, carried out internal checks, and prepared the manuscript. The finite programs certify the scalar bounds, and the operator argument is proved in the text. There has been no external peer review.

The three scalar checkers and nine auxiliary Lean results are available in the 
\href{https://github.com/jbkjr/mobius-ladders/releases/tag/v1.0.0}{verification release, version 1.0.0}.

\end{document}